\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{booktabs,tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{mapsto}{007C}
  \pdfglyphtounicode{unionmulti}{228E}
\fi
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdfauthor={Zhenyu Sun},pdftitle={Coherence for adjunctions in strict higher categories},
  pdfsubject={Higher category theory, 18N20, 18N30, 18N40}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\A}{\mathbb A}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\N}{\mathcal N}
\newcommand{\U}{\mathsf U}
\newcommand{\K}{\mathsf K}
\newcommand{\W}{\mathsf W}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Core}{\operatorname{Core}}
\newcommand{\ope}[2]{[#1,#2]_{\mathrm{oplax}}}
\newcommand{\lax}[2]{[#1,#2]_{\mathrm{lax}}}
\newcommand{\st}{\mathbf{Str}_{\omega}}
\newcommand{\ho}{\mathrm h}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\adm}{\mathrm{adm}}
\newcommand{\SW}{\mathsf{SW}}
\newcommand{\Lab}{\mathsf{Lab}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\X}{\mathcal X}
\newcommand{\Mor}{\operatorname{Mor}}
\newcommand{\Path}{\operatorname{Path}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\free}{\mathrm{free}}

\title{Coherence for adjunctions in strict higher categories}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
We prove Ara\'ujo's coherence conjectures for adjunctions and adjoint equivalences in strict higher categories. Two cusps and one swallowtail, each carrying a recursive adjoint equivalence, suffice in every dimension~$n\geq2$, including~$\omega$. With weakly invertible higher transformations, evaluation at the left adjoint is a trivial fibration onto the full subgroupoid of arrows admitting right adjoints. We lift the last cusp and the swallowtail together by taking mates with fixed boundary. A fold map then gives lifts of all globular boundaries.

For~$(\infty,2)$-categories we give a finite homotopy colimit presentation of the walking adjunction. Replacing the top equations of the recursive presentation by independent paths introduces extra iterated loop spaces whose multiplicity is a Pell number.
\end{abstract}

{\small\linespread{0.91}\selectfont
\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

In a two-category, a right adjoint to a fixed arrow, together with its unit, is unique up to a unique compatible isomorphism. In a three-category the triangle identities themselves become choices of three-cells, called cusps. These choices are linked by a swallowtail equation. In dimension four that equation becomes a choice of four-cell, and the cusps acquire their own coherence data. Does the same rule suffice in every dimension?

Ara\'ujo proved coherence results in dimensions three and four~\cite{A3,A4} and proposed two recursive presentations in~\cite[\S6]{A4}. One equips an equivalence with an inverse and a single coherent triangle. The other equips the two cusps and one swallowtail of an adjunction with this first structure. We prove Conjectures~6.2 and~6.4 of~\cite{A4} using the weak invertibility convention for mixed components explained in Section~\ref{sec:gray}. The result concerns strict functors out of the specified presentations, including their top equations.

Let~$D_k$ be the walking~$k$-cell. Write~$\E_{n,k}$ for the recursive adjoint~$k$-equivalence and~$\A_n$ for the recursive adjunction with distinguished arrow~$\ell$, as defined in Section~\ref{sec:present}. For a strict~$n$-category~$\C$, write~$\Map(P,\C)$ for the strict~$n$-groupoid of strict functors and weakly invertible higher transformations, with the convention of Lemma~\ref{lem:map}. The superscript~$L$ selects the full subgroupoid on arrows admitting a right adjoint in the homotopy two-category~$\ho_2\C$. The superscript~$\rev$ selects the full subgroupoid on reversible cells.

\begin{theorem}\label{th:main}
Let~$\C$ be a strict~$n$-category, $1\leq n<\infty$. For~$n\geq2$ evaluation at the left adjoint is a trivial fibration of strict~$n$-groupoids
\begin{equation}\label{eq:adj}
 \Map(\A_n,\C)\longrightarrow\Map^L(D_1,\C)\,.
\end{equation}
For~$1\leq k\leq n$ evaluation at the principal~$k$-cell is a trivial fibration
\begin{equation}\label{eq:ae}
 \Map(\E_{n,k},\C)\longrightarrow\Map^\rev(D_k,\C)\,.
\end{equation}
Both statements hold for strict~$\omega$-categories with the untruncated presentations~$\A$ and~$\E_k$.
\end{theorem}

Here a trivial fibration admits lifts against all globular boundary inclusions. This gives a coherent extension of each eligible cell, a comparison between any two extensions over that cell, and fillers for every higher parallel boundary. In finite dimension it includes uniqueness at the top.

\paragraph{Why one swallowtail suffices.}
Fix a left adjoint~$\ell:X\to Y$. We choose the remaining data in pairs,
\begin{equation*}
 (r,u),\qquad(c,\beta),\qquad(\alpha,\sigma)\,.
\end{equation*}
After choosing the right adjoint~$r$ and unit~$u$, the right cusp~$\beta$ compares the mate of the counit~$c$ to~$1_r$. The same mate correspondence, now applied between fixed two-cells, takes the other cusp~$\alpha$ to a three-cell starting at~$u$. Pasting with~$\beta$ closes it to a loop at~$u$. This operation on~$\alpha$ is a weak equivalence of hom categories. The swallowtail~$\sigma$ compares its value to the identity, so the last pair is again a choice of a preimage together with its comparison. This is the equivalence in~\eqref{eq:critical}.

\paragraph{Why the lifts are coherent.}
We make each choice relative to a folk fibration~$p:\C\to\D$, keeping a prescribed coherent adjunction on~$p\ell$ fixed. For the free inclusions~$P\to Q$ used here, this lifting property says exactly that the fold~$Q\amalg_P Q\to Q$ is a weak equivalence. Gray monoidality then permits a lift of a higher transformation to be changed on its entire boundary. Theorem~\ref{th:relative} proves the relative form of both assertions. Corollary~\ref{cor:partial} allows intermediate data to be fixed as well.

\paragraph{Weak targets.}
Riehl and Verity established homotopical uniqueness for coherent adjunctions~\cite[Theorem~4.4.18]{RV}. Abell\'an identified the universal property of the walking adjunction for~$(\infty,2)$-categories~\cite[Theorem~5.1]{Ab}. In Section~\ref{sec:weak} we recover its space of labels by interpreting the three pairs as homotopy fibres. This gives a finite homotopy colimit presentation. Section~\ref{sec:pell} computes what changes if every terminal equation is replaced by an independent path. Section~\ref{sec:unit} uses the mate correspondence to detect left adjoints in representatives with weak units.

\section{The two presentations}\label{sec:present}

The finite presentations are easier to compare if one first writes down all their generators in a strict~$\omega$-category. A relation in dimension~$n$ then comes from the boundary of a generator of dimension~$n+1$.

\paragraph{Conventions.}
We write~$\st$ for strict~$\omega$-categories and strict functors, regarding strict~$n$-categories as having only identities above dimension~$n$. Composition is read from right to left. A dot denotes composition along the highest common boundary indicated by the types. Juxtaposition denotes composition of arrows or whiskering, with identities inserted as necessary. For parallel~$(j-1)$-cells~$x,y$, the objects of the iterated hom~$\C_j(x,y)$ are the~$j$-cells from~$x$ to~$y$. We abbreviate~$\C_1(x,y)$ to~$\C(x,y)$.

A positive-dimensional cell is \emph{reversible} if, in the iterated hom where it is an arrow, it has a reverse with reversible comparisons from both composites to the identities. We take the greatest fixed point of this condition~\cite[Definition~3.1.1]{FHM}. To prove reversibility by coinduction it suffices to exhibit a family containing the cell in which each member has a reverse and both comparison cells belong to the family. To include the reverses themselves as in~\cite[\S1.2]{AL}, adjoin one chosen reverse for each member. Its comparisons are the original ones in the opposite order. We write~$x\simeq y$ if there is a reversible cell from~$x$ to~$y$. This relation respects composition, by interchange and closure of reversible cells under composition and whiskering~\cite[\S4.2]{LMW}.

We use two truncations. In~$\ho_m\C$ we keep the lower cells and take classes of~$m$-cells modulo~$\simeq$. In particular an arrow is reversible exactly when its class in~$\ho_1\C$ is invertible. The left adjoint~$\tau_m$ to the inclusion of strict~$m$-categories instead identifies the two ends of \emph{every} $(m+1)$-cell, taking the congruence they generate. It is~$\ho_2$ that detects adjunctions and~$\tau_n$ that imposes the relations of a presentation.

\subsection{Recursive adjoint equivalences}
Start with the walking~$k$-cell~$D_k$, for~$k\geq1$. Regard its principal cell as an arrow~$f:x\to y$ in the appropriate iterated hom. Freely adjoin
\begin{equation}\label{eq:half}
 g:y\to x,\qquad a:1_x\to gf,\qquad d:fg\to1_y,\qquad
 t:(df)\cdot(fa)\to1_f\,.
\end{equation}
Call~$f$ the head of this step. Apply the same rule to the three new heads~$a,d,t$, using fresh generators each time. Their degrees are~$k+1,k+1,k+2$. The union of these free extensions defines~$\E_k$. At each step there is just one triangle, on the head.

In any labelling of~$\E_k$ every head is reversible. Take the family of all heads and all their specified reverses. For the two comparisons on~$f$ use the specified reverse of~$a$ and the cell~$d$. They also serve, in the opposite order, for~$g$. This exhibits the required family.

Write~$\E_{n,k}=\tau_n\E_k$. A head in degree~$n$ acquires an inverse subject to the two inverse equations. A head in degree~$n+1$ imposes equality of its faces. Higher heads impose no further conditions. These are the terminal clauses of~\cite[Definition~6.1]{A4}. In particular
\begin{equation*}
 \tau_n D_{n+1}\ \cong\ \E_{n,n+1}\ \cong\ D_n\,.
\end{equation*}
Thus evaluation in the terminal case~$k=n+1$ is an isomorphism, even for~$n=0$.

\subsection{Two cusps and a swallowtail}
Start with
\begin{equation*}
 \ell:X\longrightarrow Y,\quad r:Y\longrightarrow X,\qquad
 u:1_X\to r\ell,\quad c:\ell r\to1_Y\,.
\end{equation*}
Define
\begin{equation}\label{eq:triangles}
 L=(c\ell)\cdot(\ell u),\qquad R=(rc)\cdot(ur)\,.
\end{equation}
The principal three-cells and the four-cell are
\begin{gather}
 \alpha=C_\ell^{-1}:1_\ell\longrightarrow L,\qquad
 \beta=C_r:R\longrightarrow 1_r\,,\label{eq:cusps}\\
 \sigma=\SW:\big((\beta\ell)u\big)\cdot\big((r\alpha)u\big)
        \longrightarrow 1_u\,.\label{eq:sw}
\end{gather}
Here~$(r\alpha)u$ is the three-cell obtained by composing~$r\alpha$ with the identity on~$u$ at the two-cell level, and similarly for~$(\beta\ell)u$. Strict interchange identifies the intermediate two-cells, since
\begin{equation}\label{eq:inter}
 (rL)\cdot u
 =(rc\ell)\cdot(r\ell u)\cdot u
 =(rc\ell)\cdot(ur\ell)\cdot u
 =(R\ell)\cdot u\,.
\end{equation}
The notation~$C_\ell^{-1}$ names the chosen cusp. Its reverse will be a separate generator. The choice of~$1_u$ in~\eqref{eq:sw} fixes the unit convention for the swallowtail~\cite[Definition~6.3]{A4}.

Attach independent copies of~$\E_3,\E_3,\E_4$ along the globes of~$\alpha,\beta,\sigma$, respectively. Denote the resulting free strict~$\omega$-category by~$\A$ and put~$\A_n=\tau_n\A$. This gives Ara\'ujo's recursive presentation~\cite[Definition~6.3]{A4}, extended to~$n=2$ by truncation. One can use the counit convention instead, as explained in Remark~\ref{rem:other}.

\paragraph{Partial data.}
The inclusions
\begin{equation*}
 D_1\ \subset\ \U\ \subset\ \K\ \subset\ \W\ \subset\ \A
\end{equation*}
successively adjoin~$(r,u)$, then~$(c,\beta)$, then~$(\alpha,\sigma)$, and finally the recursive structures. For each stage we call a labelling \emph{admissible} under the condition in the table. In particular a unit in the second row must admit a compatible counit.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Stage & Admissibility of a label in~$\C$\\
\midrule
$D_1$ & $\ell$ admits a right adjoint in~$\ho_2\C$\\
$\U$ & $u$ is a unit for~$\ell\dashv r$ in~$\ho_2\C$\\
$\K$ & $u,c$ exhibit that adjunction and~$\beta$ is reversible\\
$\W$ & $\alpha,\beta,\sigma$ are reversible\\
$\A$ & all labels\\
\bottomrule
\end{tabular}
\end{center}
A label on~$\W$ satisfying the stated condition already gives both triangular identities in~$\ho_2\C$. For~$n=2$ the cusps are equations and the swallowtail is automatic. For~$n=3$ the cusps are isomorphisms and the swallowtail is the specified equation. At~$n=4$ each cusp carries the first nontrivial use of the one-triangle presentation~\eqref{eq:half}.

\subsection{Counting the generators}
Let~$e_0=0$, $e_1=1$ and~$e_m=2e_{m-1}+e_{m-2}$ for~$m\geq2$. To see why these Pell numbers occur, let~$b_j$ count the heads of degree~$j$ in~$\A$, excluding their named reverses. The two cusps give~$b_3=2$. Their four comparisons and the swallowtail give~$b_4=5$. Each application of~\eqref{eq:half} produces two heads one dimension higher and one head two dimensions higher. Hence
\begin{equation*}
 b_j=2b_{j-1}+b_{j-2}=e_{j-1}\qquad(j\geq5)\,.
\end{equation*}
Thus~$\A_n$ has two generators in each of degrees zero, one and two, and~$2e_{j-1}$ in degree~\mbox{$3\leq j\leq n$}. There are~$e_n$ terminal equations, counting one per head of degree~$n+1$. Its formal reverse would repeat the same equation.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
$n$ & Generator counts in degrees~$3,\ldots,n$ & Equations in degree~$n+1$\\
\midrule
$2$ & $\text{none}$ & $2$\\
$3$ & $4$ & $5$\\
$4$ & $4,\ 10$ & $12$\\
$5$ & $4,\ 10,\ 24$ & $29$\\
$6$ & $4,\ 10,\ 24,\ 58$ & $70$\\
\bottomrule
\end{tabular}
\end{center}
These are counts for this presentation. Section~\ref{sec:pell} explains why a different Pell number measures the effect of replacing the equations by freely chosen paths.

\section{Lifting along an equivalence}\label{sec:mate}

Given an equivalence~$H$ and an object~$b$ of its target, we may choose~$x$ and a comparison~$b\simeq Hx$. We will need to prescribe the images of both choices under a change of target. Full faithfulness in the homotopy category first gives the desired image up to a reversible two-cell. A fibration then lets us correct the image while fixing the boundary.

\subsection{The folk model structure}
We use the folk model structure of Lafont, M\'etayer and Worytkiewicz~\cite{LMW} in the form recalled in~\cite[\S\S1.3--1.8]{AL}.
\begin{enumerate}
\item Every object is fibrant. The generating cofibrations are the boundary inclusions~$\partial D_i\to D_i$, including~$\varnothing\to D_0$. Freely adding generators, possibly in stages, gives a cofibration.
\item A folk weak equivalence is essentially surjective and is essentially surjective on cells of each positive degree between any prescribed parallel lifts of their boundary. Here essential surjectivity is taken up to a reversible cell one degree higher. It induces weak equivalences on all fixed-boundary hom categories.
\item By~\cite[Proposition 6.1.2 and Theorem 6.2.6]{FHM}, the folk fibrations are exactly the \emph{equifibrations}. If~$p:\C\to\D$ is such a fibration, $x$ is a cell in~$\C$ and~$v:px\to y'$ is reversible, there is a reversible~$\bar v:x\to y$ with~$p\bar v=v$. The target is allowed to vary. Every induced functor on fixed-boundary hom categories is again an equifibration.
\end{enumerate}

A map is a trivial fibration precisely when it lifts against all the boundary inclusions. Thus it is surjective on objects and on cells with \emph{prescribed} parallel boundary. We call an object contractible if its map to~$D_0$ is a weak equivalence. Since all objects are fibrant, this is equivalent to filling every globular boundary, including the empty one.

A folk weak equivalence~$F$ reflects reversibility. Indeed, consider the family of positive-dimensional cells whose images are reversible. For a member of the family, lift a reverse of its image up to a reversible comparison with fixed boundary. This lift belongs to the family. Both composites now have images reversibly related to identities. Lift the two comparisons up to reversible higher cells, again with the prescribed boundaries. Their lifts belong to the same family, so coinduction applies. Here we use that a cell reversibly related to a reversible cell is reversible, as is seen in~$\ho_1$ of the appropriate iterated hom.

Consequently~$\ho_1F$ is an equivalence of categories. Essential surjectivity and fullness follow from the conditions in degrees zero and one. For faithfulness, lift a reversible two-cell between images up to a reversible three-cell. Reflection makes the lifted two-cell reversible. All these assertions apply in each fixed-boundary hom as well.

\begin{lemma}\label{lem:nat}
Suppose two strict functors in opposite directions have both composites linked to the identities by strict natural transformations with reversible components. Then both functors are folk weak equivalences. In particular, composition on either side with a reversible cell is a weak equivalence of the corresponding hom categories.
\end{lemma}
\begin{proof}
A strict natural transformation of this form is an oplax transformation whose object components are reversible and whose higher comparison cells are identities. It therefore defines a right homotopy by~\cite[Theorem 1.16 and Remark 1.17]{AL}. Right homotopic maps agree after localization, since the two endpoint projections of the path object become the same inverse of its constant path map. The functors are consequently inverse in the homotopy category. For the second assertion use composition with a chosen reverse. The two reversible witnesses supply the natural transformations by strict interchange.
\end{proof}

\begin{lemma}[Lifting a comparison]\label{lem:pair}
Consider a strictly commuting square
\begin{equation*}
\begin{tikzcd}[column sep=large]
 \M\arrow[r,"H"]\arrow[d,"p"']&\N\arrow[d,"q"]\\
 \M'\arrow[r,"H'"']&\N'.
\end{tikzcd}
\end{equation*}
The vertical maps are equifibrations and the horizontal maps are folk weak equivalences. Given~$b\in\N$, $x'\in\M'$ and a reversible~$e':qb\to H'x'$, there exist~$x\in\M$ and a reversible~$e:b\to Hx$ with
\begin{equation*}
                         px=x',\qquad qe=e'\,.
\end{equation*}
The same conclusion holds for~$e':H'x'\to qb$, with~$e$ reversed.
\end{lemma}
\begin{proof}
Choose~$x_0$ and a reversible~$e_0:b\to Hx_0$. Full faithfulness of~$\ho_1H'$ supplies an isomorphism represented by a reversible~$v:px_0\to x'$ such that
\begin{equation*}
                 [H'v][qe_0]=[e']\,.
\end{equation*}
Brackets here denote classes in~$\ho_1$. Lift~$v$ to a reversible~$\bar v:x_0\to x$. Put~$e_*=(H\bar v)e_0$. Then~$qe_*$ and~$e'$ are parallel and represent the same class. A reversible two-cell~$qe_*\to e'$ lifts from~$e_*$ by the equifibration property of~$q$. Its target~$e$ has precisely the prescribed image and is reversible because~$e_*$ is. In this last lift the entire boundary of the one-cell is fixed by globularity.

For the reverse orientation choose~$e_0:Hx_0\to b$ and solve~$[e'][H'v]=[qe_0]$. Use~$e_*=e_0H(\bar v^{-})$ for any weak inverse~$\bar v^{-}$ of the lifted arrow. The same rectification works. In a one-category the last comparison is equality. In dimension zero the horizontal functors are bijections and the assertion is immediate.
\end{proof}

\subsection{Mates with a fixed boundary}
Fix representatives~$(\ell,r,u,c)$ of an adjunction in~$\ho_2\C$. We know that~$L\simeq1_\ell$ and~$R\simeq1_r$. The mate correspondence uses these comparisons without requiring any relation between them.

\begin{lemma}\label{lem:mates}
For~$a:Z\to X$ and~$b:Z\to Y$ the functors
\begin{align*}
 \Phi_{a,b}:\C_2(\ell a,b)&\longrightarrow\C_2(a,rb),&
 t&\longmapsto(rt)\cdot(ua)\,,\\
 \Psi_{a,b}:\C_2(a,rb)&\longrightarrow\C_2(\ell a,b),&
 w&\longmapsto(cb)\cdot(\ell w)
\end{align*}
are folk weak equivalences. They induce weak equivalences on all fixed-boundary hom categories.
\end{lemma}
\begin{proof}
Interchange moves the variable cell past the fixed unit or counit. For instance,
\begin{equation*}
 \Psi\Phi(t)=(cb)\cdot(\ell rt)\cdot(\ell ua)
 =t\cdot(c\ell a)\cdot(\ell ua)=t\cdot(La)\,.
\end{equation*}
Likewise~$\Phi\Psi(w)=(rcb)\cdot(r\ell w)\cdot(ua)=(Rb)\cdot w$. The same interchanges apply to higher cells in the variable position, so these are equalities of functors. Whiskering the two triangle comparisons gives strict natural transformations from these composites to the identities, with reversible components. Apply Lemma~\ref{lem:nat} and the fixed-boundary characterization of weak equivalences.
\end{proof}

We use two instances of the lemma. In the second we also pass to arrows between prescribed objects.
\begin{align}
 T=\Phi_{r,1_Y}:\C_2(\ell r,1_Y)&\longrightarrow\C_2(r,r),&
 T(t)&=(rt)\cdot(ur)\,,\label{eq:T}\\
 J=\Phi_{1_X,\ell}:\C_2(\ell,\ell)&\longrightarrow\C_2(1_X,r\ell),&
 J(z)&=(rz)\cdot u\,.\label{eq:J}
\end{align}

\begin{remark}\label{rem:extend}
Both functors depend only on~$\ell,r,u$. For an admissible unit, take any compatible~$c_0$ to prove that~$T$ is an equivalence. If~$T(c)\simeq1_r$, then~$T(c)\simeq T(c_0)$. Full faithfulness of~$\ho_1T$ gives~$c\simeq c_0$. Thus the right triangle alone forces the left one once the specified unit is known to be admissible.
\end{remark}

\section{Lifting the generators}\label{sec:object}

We now fix all the data in a target~$\D$ and lift along an equifibration~$p:\C\to\D$. The argument for a reversible head isolates the two choices that recur in higher dimensions. For a general left adjoint the first choice changes, since composition with the left adjoint need no longer be an equivalence.

\subsection{A reversible head}
\begin{proposition}\label{prop:equivlift}
Let~$p:\C\to\D$ be an equifibration. If~$f$ is a reversible~$k$-cell of~$\C$, every labelling~$\E_k\to\D$ with head~$pf$ lifts to a labelling with head~$f$.
\end{proposition}
\begin{proof}
Pass to the iterated hom in which~$f:x\to y$ is a one-cell, using the same letters for the induced fibration. First lift~$g$ and~$a$ in~\eqref{eq:half}. Apply Lemma~\ref{lem:pair} to
\begin{equation*}
         \C(y,x)\longrightarrow\C(x,x),\qquad g\longmapsto gf,
                       \qquad b=1_x\,,
\end{equation*}
and to its counterpart in~$\D$. Both functors are weak equivalences by Lemma~\ref{lem:nat}. We obtain~$g$ and a reversible~$a:1_x\to gf$ over the prescribed pair. Since~$f$ is reversible, so is~$g$.

Next apply Lemma~\ref{lem:pair} with~$b=1_f$ to
\begin{equation*}
       \C_2(fg,1_y)\longrightarrow\C_2(f,f),
       \qquad d\longmapsto (df)\cdot(fa)\,.
\end{equation*}
Whiskering by~$f$ is a local weak equivalence and composition with~$fa$ is a weak equivalence. The same holds in~$\D$. This gives~$d$ and the prescribed reversible triangle~$t$ over their given images. The cell~$d$ is reversible, since~$(df)\cdot(fa)$ and~$fa$ are reversible and the functor given by whiskering with~$f$ reflects reversibility. The argument covers either orientation for the triangle.

This lifts the first step of~\eqref{eq:half}. Repeat on the three new reversible heads~$a,d,t$ in their respective hom categories. At every finite depth there are finitely many nodes. Their data are independent once the heads have been specified, so the choices at one depth extend those at the preceding depths. Taking their union proves the claim. This also constructs a structure on an arbitrary reversible cell by taking~$\D$ terminal.
\end{proof}

For the opposite direction of~$t$, the lifting of one step is the strict case of the marked half-adjoint lifting theorem of Fujii, Hoshino and Maehara~\cite[Definition~C.0.2 and Proposition~C.0.3]{FHM}. The proof above works in both directions and isolates the comparison argument needed for a general adjunction.

\begin{corollary}\label{cor:interval}
The source~$D_{k-1}\to\E_k$ is a trivial cofibration. The collapse \mbox{$\E_k\to D_{k-1}$} is a trivial fibration. The source inclusions for~$k\geq1$ form a generating set of folk trivial cofibrations.
\end{corollary}
\begin{proof}
In a lifting problem against a folk fibration, first lift the reversible head with its specified source and then apply Proposition~\ref{prop:equivlift}. Conversely, if a map lifts against every source inclusion, give any reversible cell in its target an~$\E_k$-structure by the terminal case of that proposition. Lifting the structure lifts the reversible cell with given source. This characterizes folk fibrations. These maps are between small objects in the sense of the small object argument, since~$\st$ is locally presentable~\cite[\S1.6]{AL}.

The collapse is a retraction of the source inclusion, hence a weak equivalence. The only reversible cells of positive degree in~$D_{k-1}$ are identities, so the collapse is an equifibration.
\end{proof}

In particular~$\E_1$ is a contractible model of the coherent walking equivalence. It can be compared under~$D_1$ with the model proved contractible in~\cite[Theorem~1.33]{HLOR}. The map from~$D_1$ selecting the distinguished equivalence in that model extends over~$\E_1$ by Proposition~\ref{prop:equivlift}, and every such extension is a weak equivalence by contractibility.

\subsection{A left adjoint}
The difficulty in lifting an adjunction lies in the last cusp. Choosing it independently of the swallowtail would leave a prescribed three-dimensional loop to contract. We will choose the cusp and the contraction together.

\begin{proposition}[Relative adjunction lifting]\label{prop:adjlift}
Let~$p:\C\to\D$ be an equifibration. Let~$P$ be any of~$D_1,\U,\K,\W$. Given an admissible~$a:P\to\C$ and a labelling~$d:\A\to\D$ with~$d|_P=pa$, there is a labelling~$h:\A\to\C$ satisfying
\begin{equation*}
                         h|_P=a,\qquad ph=d\,.
\end{equation*}
\end{proposition}
\begin{proof}
Use primes for the data of~$d$. Begin with the first pair not already specified by~$a$ and leave all earlier data fixed.

\smallskip\noindent
\textit{The right adjoint and the unit.}
Choose a temporary adjunction~$(\ell,r_0,u_0,c_0)$ in~$\ho_2\C$ and take representatives. In~$\ho_2\D$ there is a unique invertible two-cell~$[v]:pr_0\to r'$ taking~$pu_0$ to~$u'$. It is represented by
\begin{equation*}
                     v=(r'pc_0)\cdot(u'pr_0)\,.
\end{equation*}
In~$\ho_2\D$ the mate bijection sends~$w:pr_0\to r'$ to~$(w\,p\ell)\cdot pu_0$ and has inverse \mbox{$z\mapsto(r'pc_0)\cdot(z\,pr_0)$}. The two composites reduce to the identities by the two triangles. Thus
\begin{equation*}
 [(v\,p\ell)\cdot pu_0]=[u']\,,
\end{equation*}
and the comparison in the opposite direction is inverse to~$[v]$ by uniqueness. In particular~$v$ is reversible. Lift~$v$ to a reversible~$\bar v:r_0\to r$ and set~$u_*=(\bar v\ell)\cdot u_0$. Lift a reversible three-cell~$pu_*\to u'$ with source~$u_*$. Its target is a unit~$u$ over~$u'$. To check the unit condition, transport the original adjunction along~$[\bar v]$ in~$\ho_2\C$. Its unit is~$[u_*]=[u]$ and its counit is represented by~$c_0\cdot(\ell\bar v^{-})$.

\smallskip\noindent
\textit{The counit and the right cusp.}
Use Lemma~\ref{lem:pair} for~$T$ of~\eqref{eq:T} with~$b=1_r$ in the reverse orientation. The bottom input is~$c'$ and~$\beta':T'(c')\to1_{r'}$. The functors are weak equivalences by Lemma~\ref{lem:mates}, using any compatible temporary counit in~$\C$. This gives~$c$ and a reversible~$\beta:R\to1_r$ over precisely those data. Remark~\ref{rem:extend} gives compatibility of~$c$ with~$u$.

\smallskip\noindent
\textit{The left cusp and the swallowtail.}
With the preceding data fixed, put~$d_u=(rL)\cdot u=(R\ell)\cdot u$ and let~$b_u=(\beta\ell)u:d_u\to u$. The functor
\begin{equation}\label{eq:critical}
 H:\C_3(1_\ell,L)\xrightarrow{\,J\,}\C_3(u,d_u)
     \xrightarrow{\,b_u\cdot(-)\,}\C_3(u,u)
\end{equation}
is a weak equivalence. Indeed~$J(1_\ell)=u$ and~$J(L)=d_u$, so the first arrow is the fixed-boundary functor of~\eqref{eq:J}. The second is composition with a reversible cell. For a three-cell~$z:1_\ell\to L$, its image is exactly the left side of the swallowtail boundary with~$z$ in place of~$\alpha$,
\begin{equation*}
 H(z)=\big((\beta\ell)u\big)\cdot\big((rz)u\big)\,.
\end{equation*}
All operations in~\eqref{eq:critical} commute strictly with~$p$. Apply Lemma~\ref{lem:pair} with~$b=1_u$ and the prescribed pair~$(\alpha',\sigma':H'(\alpha')\to1_{u'})$. We obtain~$\alpha$ and a reversible~$\sigma:H(\alpha)\to1_u$ with the exact prescribed images. The three-cell~$H(\alpha)$ is reversible as it is equivalent to the identity. Cancellation of~$b_u$ shows that~$J(\alpha)$ is reversible. Since~$J$ is a weak equivalence, it reflects reversibility of the one-cell~$\alpha$ in~$\C_2(\ell,\ell)$. Thus~$\alpha$ is reversible.

\smallskip\noindent
\textit{The recursive data.}
Apply Proposition~\ref{prop:equivlift} separately to~$\alpha,\beta,\sigma$. All common boundaries have already been matched. No higher generator in one of the three recursive structures enters the boundary of a generator in the other two. The resulting functor has both required equalities.
\end{proof}

\begin{remark}\label{rem:other}
For a swallowtail on~$c$, use~$J_c(z)=c\cdot(zr)$ in place of~$J$, with target~$\C_2(\ell r,1_Y)$. An inverse up to natural equivalence is~$I_c(t)=(t\ell)\cdot(\ell u)$. The composites are~$I_cJ_c(z)=L\cdot z$ and~$J_cI_c(t)=t\cdot(\ell R)$. Interchange gives~$c\cdot(Lr)=c\cdot(\ell R)$, so in~\eqref{eq:critical} use~$c(\ell\beta)$ in place of~$b_u$. The rest applies verbatim. Changing the orientation of the four-cell uses the other orientation of Lemma~\ref{lem:pair}.
\end{remark}

\section{Relative coherence}\label{sec:gray}

For~$D_k\to\E_k$ and for~$P\to\A$ with~$P=D_1,\U,\K,\W$, admissibility of a label on the source is equivalent to extendibility over the target. Necessity follows from reversibility of the recursive heads and sufficiency from lifting to the terminal target. We now explain why the ability to prescribe the image of an extension controls all higher cells between extensions.

\subsection{The fold of two extensions}
Let~$i:P\to Q$ be any folk cofibration. Call a label~$a:P\to\C$ \emph{extendible} if it factors through~$i$. The two inclusions into the pushout~$Q\amalg_P Q$ encode a pair of extensions of the same label.

\begin{lemma}\label{lem:fold}
The following conditions on~$i$ are equivalent.
\begin{enumerate}
\item For every folk fibration~$p:\C\to\D$, every extendible~$a:P\to\C$ and every~$d:Q\to\D$ with~$di=pa$, there is~$h:Q\to\C$ with~$hi=a$ and~$ph=d$.
\item The first inclusion~$s:Q\to Q\amalg_P Q$ is a trivial cofibration.
\item The fold~$\nabla:Q\amalg_P Q\to Q$ is a weak equivalence.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a temporary extension~$h_0$ of~$a$. The maps~$ph_0,d$ agree on~$P$, so they define the bottom arrow in
\begin{equation*}
\begin{tikzcd}[column sep=large]
 Q\arrow[r,"h_0"]\arrow[d,"s"']&\C\arrow[d,"p"]\\
 Q\amalg_P Q\arrow[r,"{(ph_0,d)}"']\arrow[ur,dashed]&\D\,.
\end{tikzcd}
\end{equation*}
A diagonal is precisely a choice of~$h$ on the second copy. Every lifting problem for~$s$ has this form. This proves the first equivalence. For the second, $s$ is a pushout of~$i$ and~$\nabla s=1_Q$.
\end{proof}

When~$P$ is cofibrant the pushout computes the homotopy pushout, since the span is cofibrant as a diagram with both arrows direct. In this case the fold condition says that~$i$ is a homotopy epimorphism. In particular this holds for~$D_k\to\E_k$ and for all four inclusions~$P\to\A$ of Section~\ref{sec:object}.

\subsection{The image in the internal Hom}
Let~$\otimes$ be the Gray tensor product on~$\st$. Fix the conventions
\begin{equation}\label{eq:curry}
 \st(S,\ope{Q}{\C})\cong\st(S\otimes Q,\C)
                  \cong\st(Q,\lax{S}{\C})\,.
\end{equation}
The two internal Homs are oplax and lax, respectively. By Gray monoidality~\cite[Theorem 5.6]{AL}, if~$i:P\to Q$ is a cofibration and~$p:\C\to\D$ is a folk fibration, then so is
\begin{equation}\label{eq:q}
 q:\ope{Q}{\C}\longrightarrow
     \ope{P}{\C}\times_{\ope{P}{\D}}\ope{Q}{\D}\,.
\end{equation}
Indeed the lifting problem against a trivial cofibration transposes to the pushout product of that cofibration with~$i$. If~$i$ is itself a trivial cofibration, the same argument against arbitrary cofibrations shows that~$q$ is a trivial fibration. Both assertions hold with the two tensor factors interchanged.

Write~$E$ and~$B$ for the source and target of~\eqref{eq:q}. Even over extendible objects a general oplax transformation in~$B$ can fail to lift. The fold condition gives an exact description of the image and permits any compatible change of boundary within it.

\begin{proposition}[Parametrized lifting]\label{prop:param}
Suppose~$i$ satisfies Lemma~\ref{lem:fold}. Then
\begin{equation}\label{eq:projection}
 \pi_1:E\times_B E\longrightarrow E
\end{equation}
is a trivial fibration. The degreewise image~$I$ of~$q$ is a strict subcategory of~$B$, and~$E\to I$ is a trivial fibration. In particular every nonempty strict fibre of~$q$ is contractible.

A~$j$-cell~$(x,d)$ of~$B$ belongs to~$I$ precisely when the transpose~$x^\sharp:P\to\lax{D_j}{\C}$ extends over~$Q$.
\end{proposition}
\begin{proof}
Apply~\eqref{eq:q} to the trivial cofibration~$s$ and the same~$p$. Internal Hom in the first variable sends the pushout to a pullback, as follows by testing against~$S$ in~\eqref{eq:curry}. Put \mbox{$B_s=E\times_{\ope{P}{\D}}\ope{Q}{\D}$}. We obtain a trivial fibration
\begin{equation*}
 \ope{Q\amalg_P Q}{\C}\longrightarrow B_s,\qquad
 (h_0,h_1)\longmapsto (h_0,p_*h_1)\,.
\end{equation*}
Pull it back along~$E\to B_s$, $h\mapsto(h,p_*h)$. The defining equalities are~$h_0=h$, $i^*h_1=i^*h$ and~$p_*h_1=p_*h$, which gives~\eqref{eq:projection}.

Here is the resulting change of lift. Let~$S\to T$ be a cofibration, let~$v:T\to E$ be a temporary lift, and suppose~$w:S\to E$ satisfies~$qw=qv|_S$. A diagonal in
\begin{equation}\label{eq:square}
\begin{tikzcd}[column sep=4.3em]
 S\arrow[r,"{(v|_S,w)}"]\arrow[d,hook]&
 E\times_B E\arrow[d,"\pi_1"]\\
 T\arrow[r,"v"']\arrow[ur,dashed]&E
\end{tikzcd}
\end{equation}
has second coordinate~$\widetilde v$ with~$q\widetilde v=qv$ and~$\widetilde v|_S=w$.

The image is closed under faces and identities. To compose two image cells along a~$k$-face, choose lifts and prescribe the matching face of the second lift to be the corresponding face of the first. This is~\eqref{eq:square} for a face inclusion~$D_k\to D_j$, a cofibration since the remaining cells of the globe can be added freely. The adjusted lifts compose. For a boundary lifting problem over~$I$, the bottom cell has a temporary lift by definition of~$I$. Taking~$S=\partial D_j$ and~$T=D_j$ now proves that~$E\to I$ is a trivial fibration. Its pullback along any object of~$I$ gives the assertion about strict fibres.

Finally, transposition gives a pair~$(x^\sharp,d^\sharp)$ with common restriction over~$\lax{D_j}{\D}$. A lift gives an extension of~$x^\sharp$. Conversely the map~$\lax{D_j}{\C}\to\lax{D_j}{\D}$ is a fibration since~$D_j$ is cofibrant. Apply the first condition of Lemma~\ref{lem:fold} to it and~$d^\sharp$, then transpose back.
\end{proof}

\begin{example}\label{ex:oplax}
In the strict two-category with one object~$[1]$ and all its endofunctors and natural transformations, take the identity adjunction on~$[1]=\{0<1\}$ at both ends of a transformation. For the left adjoint alone there is an oplax square with source component~$a$ constant at~$1$, target component~$b$ constant at~$0$, and comparison~$b\ell\to\ell a$ given by~$0\to1$. An extension to the right adjoint would require~$ar\to rb$, hence~$1\to0$. Thus for~$D_1\to\A$ and terminal~$\D$ the image need not be full.
\end{example}

\subsection{Passing to cores}
For a strict~$\omega$-category~$E$, the core~$\Core E$ contains all objects. A cell of degree~$j>0$ belongs to it if the cell and all its faces of positive degree are reversible. The witnesses to reversibility then lie in the core as well. This makes~$\Core E$ a strict~$\omega$-groupoid in the weak invertibility convention. Set
\begin{equation*}
 \Map(Q,\C)=\Core\ope{Q}{\C}\,.
\end{equation*}

For a transformation of degree~$j>0$, its component at a cell of degree~$k>0$ is called a mixed component. We use the convention at the beginning of~\cite[\S4]{AMap} and in the proofs of~\cite[Lemmas~6.2.1 and~6.2.2]{AMap}. Each mixed component must be an equivalence. In an~$n$-category this entails strict invertibility in degree~$j+k=n$.

\begin{lemma}\label{lem:map}
With this convention the finite-dimensional mapping groupoid of~\cite[Notation~4.4.2 and Remark~6.0.4]{AMap} is~$\Core\ope{Q}{\C}$. For~$\C$ of dimension~$n$ there is an isomorphism
\begin{equation*}
                       \ope{\tau_n Q}{\C}\ \cong\ \ope{Q}{\C}\,.
\end{equation*}
\end{lemma}
\begin{proof}
Take the subcategory of the oplax internal Hom defined by the mixed-component condition and then its core. If~$v$ is a reversible higher transformation in the ambient internal Hom, $v\otimes x$ is reversible for every cell~$x$ of~$Q$ by~\cite[Proposition 4.9]{AL}. Evaluation sends this tensor to the component at~$x$. The assertion applies to inverse witnesses too. Thus the full core already satisfies the mixed-component condition. The inclusion in the other direction follows by functoriality of reversibility.

For the second assertion test against any~$S$ in~\eqref{eq:curry}. By~\cite[Proposition 6.12]{AL}, $\lax{S}{\C}$ is~$n$-dimensional. Every functor~$Q\to\lax{S}{\C}$ factors uniquely through~$\tau_n Q$. Yoneda gives the isomorphism. Both internal Homs with~$n$-dimensional target agree with the ones in the corresponding finite-dimensional biclosed structure~\cite[Theorem 6.13]{AL}.
\end{proof}

\begin{example}[Why weak invertibility matters]\label{ex:mixed}
Requiring strict inverses for all mixed components would invalidate~\eqref{eq:adj} already in dimension three. Take the free strict two-category on
\begin{equation*}
 \ell:X\to Y,\qquad r_i:Y\to X,\qquad
 u_i:1_X\to r_i\ell,\qquad c_i:\ell r_i\to1_Y
 \qquad (i=0,1).
\end{equation*}
Give it exactly one three-cell between each pair of parallel two-cells. Uniqueness defines all compositions of three-cells and makes these cells invertible. Each choice of~$i$ extends to an~$\A_3$-label, since the cusps exist and the swallowtail equation holds by uniqueness.

A transformation between the labels over the identity on~$\ell$ has identity object components. Its component at~$r$ must therefore compare~$r_0$ and~$r_1$. Such a comparison exists, for instance \mbox{$(r_1c_0)\cdot(u_1r_0)$}, and is reversible using the comparison with indices exchanged. Yet no strictly invertible two-cell joins the two arrows. The number of generating two-cells in a pasting is additive under composition and invariant under interchange. A strictly invertible two-cell must have count zero, so it is an identity.
\end{example}

\begin{lemma}\label{lem:corepullback}
If~$E\to B$ is a folk fibration, then for every~$G\to B$ the canonical inclusion
\begin{equation*}
 \Core(E\times_B G)\longrightarrow\Core E\times_{\Core B}\Core G
\end{equation*}
is an isomorphism.
\end{lemma}
\begin{proof}
The inclusion follows by projection. For the converse consider a pair of reversible~$k$-cells with matching images. Give the cell in~$G$ a structure of type~$\E_k$ by Proposition~\ref{prop:equivlift} applied to the terminal fibration. Project this structure to~$B$ and lift it along~$E\to B$ with the prescribed head in~$E$. The two structures now match exactly. The resulting~$\E_k$-labelling in the pullback makes the pair reversible. Applying the same test to its positive-dimensional faces gives the desired inclusion.
\end{proof}

\begin{theorem}[Relative coherence]\label{th:relative}
For any cofibration~$i:P\to Q$ satisfying Lemma~\ref{lem:fold} and every folk fibration~$p:\C\to\D$, the map
\begin{equation}\label{eq:relative}
 \Map(Q,\C)\longrightarrow
 \Map^\ext(P,\C)
       \times_{\Map^\ext(P,\D)}\Map(Q,\D)
\end{equation}
is a trivial fibration. The superscript selects the full subgroupoid on labels extendible along~$i$. The result holds also for the cores of the lax internal Homs.
\end{theorem}
\begin{proof}
The map~$\ope{Q}{\D}\to\ope{P}{\D}$ is a fibration by~\eqref{eq:q} with terminal target. By Lemma~\ref{lem:corepullback}, the target of~\eqref{eq:relative} is the full subgroupoid of~$\Core B$ on the objects~$(a,d)$ with~$a$ extendible. These are exactly the objects of~$I$ by Lemma~\ref{lem:fold}. This settles lifting in degree zero.

Suppose a~$j$-cell of this subgroupoid is given together with a lift of its entire boundary in~$\Core E$, for~$j>0$. It is reversible in~$B$. Since~$q$ is a folk fibration, we may take a reversible lift with the prescribed source, provisionally ignoring its target. It therefore lies in~$I$. Use~\eqref{eq:square} with this temporary lift and the entire prescribed boundary. The resulting pair is reversible because~$\pi_1$ reflects reversibility. Its second coordinate is then reversible in~$E$, and its faces already lie in the core. This proves all boundary lifting properties.

The argument for the lax internal Hom uses the other order of the tensor factors in~\eqref{eq:curry}. The fold, pullback and boundary arguments are unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By Propositions~\ref{prop:equivlift} and~\ref{prop:adjlift}, the maps \mbox{$D_k\to\E_k$} and \mbox{$D_1\to\A$} satisfy Lemma~\ref{lem:fold}. Apply Theorem~\ref{th:relative} with terminal~$\D$. Extendibility is respectively reversibility and existence of a right adjoint in~$\ho_2$. For finite-dimensional targets Lemma~\ref{lem:map} identifies the resulting maps with~\eqref{eq:ae} and~\eqref{eq:adj}. All free extensions thus precede the imposition of the top equations.

These maps are also trivial fibrations in the sense of~\cite[Definitions~2.6 and~2.16]{A4}. Indeed each source inclusion~$D_{j-1}\to D_j$ is a cofibration, so lifting against globular boundaries gives source lifting. The boundary lifts give surjectivity on objects and, recursively, on the objects of every fixed-boundary hom. In degree~$n+1$ they force parallel~$n$-cells with the same image to coincide.
\end{proof}

\subsection{Prescribing partial data}
For a stage~$P$ of the adjunction presentation write~$M_P(\C)=\Map^\adm(P,\C)$, using the table in Section~\ref{sec:present}. In particular~$M_{\A}(\C)=\Map(\A,\C)$.

\begin{corollary}\label{cor:partial}
Let~$P\subseteq R$ be two stages of~$D_1\subset\U\subset\K\subset\W\subset\A$. For each folk fibration \mbox{$p:\C\to\D$}, restriction induces a trivial fibration
\begin{equation*}
 M_R(\C)\longrightarrow M_P(\C)\times_{M_P(\D)} M_R(\D)\,.
\end{equation*}
For strict~$n$-dimensional targets, $n\geq2$, the same holds for the induced maps~$\tau_n P\to\tau_n R$, which need not be inclusions.
\end{corollary}
\begin{proof}
For~$R=\A$ this follows from Proposition~\ref{prop:adjlift} and Theorem~\ref{th:relative}. In general precompose with the trivial fibration~$M_\A(\C)\to M_R(\C)$. The composite factors as
\begin{equation*}
 M_\A(\C)\longrightarrow M_P(\C)\times_{M_P(\D)}M_\A(\D)
 \longrightarrow M_P(\C)\times_{M_P(\D)}M_R(\D)\,.
\end{equation*}
The first arrow is the relative assertion for~$P\subseteq\A$ and the second is a pullback of the absolute assertion for~$R\subseteq\A$. Both are trivial fibrations. Given a boundary in~$M_R(\C)$, lift it to~$M_\A(\C)$ using cofibrancy of~$\partial D_j$, fill for the composite and project back. Lemma~\ref{lem:map} gives the finite case.
\end{proof}

\begin{corollary}[Adjoining a family of right adjoints]\label{cor:family}
Let~$P$ be any strict~$\omega$-category with a small family of specified arrows~$(\ell_s)_{s\in S}$. Form
\begin{equation*}
 Q=P\amalg_{\coprod_{s\in S}D_1}\coprod_{s\in S}\A\,.
\end{equation*}
Then~\eqref{eq:relative} is a trivial fibration for~$P\to Q$, where the indicated labels on~$P$ are the functors carrying each~$\ell_s$ to a left adjoint in the homotopy two-category.
\end{corollary}
\begin{proof}
The map is a cofibration by construction. For a fixed~$P$-label, the prescriptions and the lifts on the attached copies are independent. Apply Proposition~\ref{prop:adjlift} on each copy, first for the terminal target to characterize extendibility, then for an arbitrary fibration to check Lemma~\ref{lem:fold}.
\end{proof}

\section{A finite presentation of the walking adjunction}\label{sec:weak}

We now change the meaning of a labelling. A strict functor preserves a composite on the nose. In a weak target the boundary of a cell includes the comparisons supplied by composition. The first place where this matters here is~\eqref{eq:inter}. Its two sides are connected by a specific path, and that path enters the attaching map of the last disc.

\subsection{The attaching maps}
Work in the~$\infty$-category~$\mathbf{Cat}_{(\infty,2)}$ of~$(\infty,2)$-categories. We use spaces of maps, homotopy fibres and homotopy pushouts throughout this section. For concreteness one can take complete Segal~$\Theta_2$-spaces. The globes~$G_0,G_1,G_2$ are the images of the representables for a point, an arrow and a two-cell. Mapping out of their boundaries specifies the parallel faces with their common boundary, and the fibre of restriction is the space of cells with those faces~\cite[\S\S11.8--11.12]{Rezk}. For parallel arrows~$s,t:V_0\to V_1$ in~$\X$ write
\begin{equation*}
 B(s,t)=\Map_{\X(V_0,V_1)}(s,t)
\end{equation*}
for this space in dimension two. We take composites with their coherent associativity and unit constraints. A path in~$B(s,t)$ compares two such two-cells.

Starting at~$\ell:X\to Y$, take~$r,u,c$ as in Section~\ref{sec:present}, then paths~$\beta:R\to1_r$ and~$\alpha:1_\ell\to L$. The last datum is a path from the loop
\begin{equation}\label{eq:weakloop}
 \big((\beta\ell)u\big)\cdot\kappa\cdot\big((r\alpha)u\big)
\end{equation}
to the constant loop at~$u$ in~$B(1_X,r\ell)$. To specify~$\kappa$, apply horizontal composition to the square~$u\times u$ in the product of the two hom categories. Its two factorizations through the diagonal compare~$(r\ell u)\cdot u$ with~$(ur\ell)\cdot u$. Postcomposition with~$rc\ell$, with the associators and unitors inserted, gives the path
\begin{equation*}
 \kappa:(rL)\cdot u\longrightarrow(R\ell)\cdot u\,.
\end{equation*}
This path is fixed by the composition square. Allowing a further independent choice of it would change the boundary problem.

Here is an explicit object representing these labels. Put~$\partial G_0=\varnothing$ and take the usual globular boundaries through degree two. For~$j=2,3$ define
\begin{equation*}
 \partial G_{j+1}=G_j\amalg^h_{\partial G_j}G_j,\qquad
 G_{j+1}=G_j,\qquad
 \partial G_{j+1}\longrightarrow G_{j+1}\ \text{by the fold.}
\end{equation*}
Indeed, if~$V$ is the space of~$j$-cells over a fixed boundary, mapping out of this fold over that boundary gives~$V\to V\times V$. Its homotopy fibre at~$(v,w)$ is~$\Path_V(v,w)$. In particular a degree-four attachment fills a loop in a space of two-cells.

Begin with~$G_1$. At each step, for a generator of degree~$j$ with prescribed boundary in the preceding object~$P$, replace~$P$ by~$P\amalg^h_{\partial G_j}G_j$. Use the generators~$r,u,c,\beta,\alpha,\sigma$ in that order. Form each attaching map in the universal label on~$P$ given by its identity functor. In particular, fix~$\kappa$ once in the universal stage~$P$ containing just~$\ell,r,u,c$. Existence already follows from interchange in the homotopy bicategory of~$P$, where the two endpoints represent the same class. The composition square gives the choice described above. Carry this path along both cusp attachments. Postcomposition transports the entire boundary to every target, so~$\kappa$ stays fixed as~$\alpha$ varies. Write~$\mathcal W$ for the resulting object under~$G_1$. The universal property of each pushout identifies its mapping space with the total space of the successive choices just described.

\subsection{The three spaces of choices}
\begin{theorem}\label{th:weak}
Evaluation at~$\ell$ induces an equivalence of spaces
\begin{equation*}
     \Map_{\mathbf{Cat}_{(\infty,2)}}(\mathcal W,\X)
               \ \simeq\ \Mor_1^L(\X)\,.
\end{equation*}
Here the right side is the union of components of the arrow space admitting right adjoints in the homotopy bicategory. In particular~$\mathcal W$ is equivalent, under~$G_1$, to the ordinary walking adjunction viewed as an~$(\infty,2)$-category.
\end{theorem}
\begin{proof}
Every labelling exhibits both triangles in the homotopy bicategory. To calculate the fibre over an eligible~$\ell$, choose a base adjunction~$(\ell,r_0,u_0,c_0)$ with paths witnessing the triangles. This auxiliary choice is made for one fibre at a time.

\smallskip\noindent
\textit{Units.}
Let~$V=\X(Y,X)^\simeq$. For each~$r$ the natural map
\begin{equation*}
 B(r_0,r)\longrightarrow B(1_X,r\ell),\qquad
 v\longmapsto (v\ell)\cdot u_0
\end{equation*}
is an equivalence, with homotopy inverse~$w\mapsto(rc_0)\cdot(wr_0)$. Indeed interchange reduces the composites to composition with the two triangle pastings of the base adjunction, which are homotopic to the identities by the chosen paths. These are homotopies of maps of spaces, since they are obtained by applying composition functors to fixed paths and the variable cell. On components, uniqueness of the right adjoint with unit in the homotopy bicategory identifies precisely the reversible~$v$ with the admissible units. Restrict to those components. The space of admissible~$(r,u)$ is therefore
\begin{equation*}
                 \sum_{r\in V}\Path_V(r_0,r)\simeq *\,.
\end{equation*}
Here~$\sum$ denotes the total space of a family. Naturality in~$r$ follows from postcomposition and its associativity constraint. Equivalently, the map of families over~$V$ is given by applying the displayed unit formula to the universal equivalence over the based path space, and is an equivalence on each fibre.

\smallskip\noindent
\textit{Counit and first cusp.}
Fix such a unit. A temporary compatible counit shows that \mbox{$T:B(\ell r,1_Y)\to B(r,r)$} in~\eqref{eq:T} is an equivalence of spaces. The inverse and the homotopies are those of Lemma~\ref{lem:mates}, now using the composition square and the chosen triangle paths. The space of~$(c,\beta)$ is the homotopy fibre at~$1_r$ and is contractible. Its counit is in the component of the temporary one, so both triangles hold in the homotopy bicategory.

\smallskip\noindent
\textit{Second cusp and disc.}
With these data fixed, $J:B(\ell,\ell)\to B(1_X,r\ell)$ from~\eqref{eq:J} is an equivalence by the same argument. Applying it to paths from~$1_\ell$ to~$L$ gives an equivalence of path spaces. Concatenation with~$\kappa$ and with~$(\beta\ell)u$, including the unit identification at the start, gives an equivalence
\begin{equation*}
 \Path_{B(\ell,\ell)}(1_\ell,L)
       \longrightarrow \Omega_u B(1_X,r\ell)\,.
\end{equation*}
It sends~$\alpha$ to~\eqref{eq:weakloop}. The choices of~$\alpha$ and the disc form its homotopy fibre over the constant loop. This proves contractibility of the last family. Iterating the three contractible families gives the first claim.

By Abell\'an's universal property of the ordinary walking adjunction~\cite[Definition~4.1 and Theorem~5.1]{Ab}, restriction to the left adjoint selects left adjoints and horizontally adjointable squares. On taking maximal subgroupoids this gives precisely~$\Mor_1^L(\X)$. Indeed an equivalence square transports a right adjoint along the two vertical equivalences, and uniqueness of a right adjoint identifies the transported adjunction with the other one. Its mate is therefore invertible. Functors preserve triangle data, so the selected union of components is functorial. Both restriction maps factor naturally through it over the arrow space. The auxiliary choices used to compute a fibre need no functoriality. Yoneda gives the equivalence under~$G_1$. The proof works for any path~$\kappa$ fixed at the universal stage~$P$, so each such choice gives the same object up to equivalence under~$G_1$.
\end{proof}

\subsection{Recursive structures in weak targets}
In an~$(\infty,n)$-category, $n\geq2$, we may retain the cells through degree two and only equivalences above degree two, with their higher equivalences. This gives the underlying~$(\infty,2)$-category. By completeness in each iterated hom, paths between parallel cells with fixed boundary classify equivalences between them~\cite[Corollary~11.17 and Proposition~11.18]{Rezk}. In particular the label of~$\mathcal W$ records the two reversible cusps and the reversible swallowtail before any choices of inverses.

Interpret a recursive presentation by taking successive total spaces over the spaces of cells with the indicated boundaries. Each pasting uses the structural comparisons of the target. For a head of degree~$n$ take an inverse and impose the two inverse equations. When the spaces of~$n$-cells with fixed boundary are~$0$-truncated, an equation between such cells has an empty or contractible space of witnesses.

\begin{corollary}\label{cor:finiteweak}
Let~$\X$ be an~$(\infty,n)$-category with~$0$-truncated spaces of~$n$-cells over fixed boundaries. Evaluation induces an equivalence from the space~$\Lab_n(\X)$ of recursive adjunction labels to~$\Mor_1^L(\X)$. The space of recursive adjoint equivalence structures on any given reversible~$k$-cell, $1\leq k\leq n$, is contractible.
\end{corollary}
\begin{proof}
Consider first a head~$f$ in its iterated hom. At the top dimension the inverse is unique if it exists, and both equations are propositions. Below the top, a completed structure on~$f$ forces~$a,d$ in~\eqref{eq:half} to be reversible by descending induction on degree. These two witnesses make~$f$ reversible.

Conversely, fix a reversible~$f:x\to y$. The pairs~$(g,a)$ with~$a$ reversible form the homotopy fibre at~$1_x$ of precomposition by~$f$ on the cores of the hom objects. This map is an equivalence, with inverse up to homotopy given by precomposition with a reverse. For any such pair consider
\begin{equation*}
 d\longmapsto(df)\cdot(fa)
\end{equation*}
on the two-cell spaces from~$fg$ to~$1_y$ and from~$f$ to itself. Whiskering by~$f$ and composing with~$fa$ are equivalences, so the pairs~$(d,t)$ form a contractible fibre at~$1_f$. Here~$t$ is a path, hence either a reversible next cell or the top equation. The triangle makes~$df$ reversible, and whiskering by~$f$ reflects reversibility, so~$d$ is reversible. Apply the induction hypothesis independently at every new head that is still a cell.

For~$n=2$ the two triangle paths in Theorem~\ref{th:weak} are propositions and the final disc is automatic. For~$n=3$ the disc is a proposition. In all dimensions the recursive structures on the remaining heads have contractible fibres by the preceding argument. Forgetting them is an equivalence, so Theorem~\ref{th:weak} applies.
\end{proof}

\begin{remark}
Without the truncation assumption one may stop the recursion at any depth by requiring the exposed heads to be reversible. Each further step has contractible fibres by the same two comparisons, so the homotopy limit of this tower is equivalent to the initial space of labels of~$\mathcal W$. This interpretation uses homotopy pushouts directly. It requires no comparison between such pushouts and the nerve of a strict presentation.
\end{remark}

\section{Replacing equations by paths}\label{sec:pell}

The fixed-boundary truncation in Corollary~\ref{cor:finiteweak} has a specific role. In a space of positive homotopical dimension a path witnessing an equation can carry information of its own. We determine that information for the presentation of Section~\ref{sec:present}.

Fix~$n\geq2$ and an~$(\infty,2)$-category~$\X$. Use the generators of~$\A_n$ through degree~$n$. For each of the~$e_n$ displayed equations take an \emph{independent path} in the corresponding space of~$n$-cells. In particular the inverse of each head of degree~$n$ comes with two paths witnessing the two inverse equations. All lower generators and attaching maps have the interpretation of Section~\ref{sec:weak}. Let~$\Lab_n^\free(\X;\ell)$ denote this space of labels over~$\ell$.

\begin{theorem}\label{prop:pell}
For a left adjoint~$\ell:X\to Y$ in~$\X$ there is an equivalence of spaces
\begin{equation}\label{eq:defect}
 \Lab_n^\free(\X;\ell)
 \ \simeq\ \left(\Omega_{1_\ell}^{\,n-1}B(\ell,\ell)\right)^{e_{n-1}}\,.
\end{equation}
For~$n\geq3$ the factors are indexed by the heads of degree~$n$. For~$n=2$ the single factor measures the missing swallowtail. If~$\ell$ has no right adjoint, the label space is empty.
\end{theorem}

\begin{proof}
Both triangle paths occur for every~$n$, so a label implies existence of a right adjoint. Assume from now on that~$\ell$ is a left adjoint.

\smallskip\noindent
\textit{The case of two triangles.}
For~$n=2$ retain~$(r,u,c,\beta)$ and postpone~$\alpha$. Restrict the retained data to admissible~$(r,u)$. This is exactly the locus where~$\alpha$ can exist. Indeed the two triangles imply admissibility, and for an admissible unit the argument with~$T$ in Theorem~\ref{th:weak} implies the left triangle from the right one. The retained space is contractible by the first two steps of that proof. Over any point the missing path belongs to~$\Path_{B(\ell,\ell)}(1_\ell,L)$. Its image under~\eqref{eq:weakloop} identifies this space with~$\Omega_u B(1_X,r\ell)$. The pointed equivalence~$J$ identifies the latter with~$\Omega_{1_\ell}B(\ell,\ell)$.

\smallskip\noindent
\textit{The retained choices in higher dimensions.}
For~$n\geq3$ keep all the data of~$\mathcal W$, including the disc, which is itself a top path for~$n=3$. At each head~$f$ of degree~$n$ retain~$(g,a)$ and postpone~$d$ in the notation of~\eqref{eq:half}. The postponed paths have degree~$n+1$ and enter no later boundary. At lower heads keep both pairs~$(g,a)$ and~$(d,t)$, even when~$t$ has degree~$n+1$.

Every recursive head has degree at least three, so it is reversible in~$\X$. Each retained pair has contractible space of choices by the two fibre calculations in Corollary~\ref{cor:finiteweak}, which use no truncation when the comparisons are paths. Together with Theorem~\ref{th:weak} this proves that the retained space is contractible. There is one postponed path per terminal head, hence~$b_n=e_{n-1}$ such paths.

\smallskip\noindent
\textit{The missing triangles.}
Since the retained space is contractible, the inclusion of the homotopy fibre over any one retained label into the total space is an equivalence. Fix such a label. Its choices of~$d$ are independent. For a fixed terminal head~$f:x\to y$, let~$V_f$ be the space of~$n$-cells with boundary~$(x,y)$. The space of paths~$d:fg\to1_y$ is equivalent to~$\Omega_f V_f$ by the map
\begin{equation*}
 d\longmapsto(df)\cdot(fa)\,.
\end{equation*}
Indeed precomposition with~$f$ induces an equivalence on path spaces, and concatenation with~$fa$ shifts the starting point to~$f$. This loop is exactly the boundary that the next triangle~$t$ would contract.

To compute~$\Omega_f V_f$, observe that for any path~$p:s\to t$ in a space~$V$,
\begin{equation*}
 \Omega_p\Path_V(s,t)\simeq\Omega_s^2 V\,.
\end{equation*}
Concatenation with the reverse of~$p$ identifies the path space with~$\Omega_s V$ and takes~$p$ to the constant loop up to the backtracking homotopy. Apply this identity~$n-2$ times. Every descendant of a cusp or of the swallowtail lies over the same pair of parallel one-cells as its root. Thus we obtain an~$(n-1)$-fold loop space on one of
\begin{equation*}
 \big(B(\ell,\ell),1_\ell\big),\qquad
 \big(B(r,r),1_r\big),\qquad
 \big(B(1_X,r\ell),u\big)\,.
\end{equation*}
Here the cusp paths identify~$L$ with~$1_\ell$ and~$R$ with~$1_r$ whenever a change of basepoint is needed. The first two pointed spaces map by equivalences to the third, via~$z\mapsto(rz)\cdot u$ and~$v\mapsto(v\ell)\cdot u$ respectively, by Theorem~\ref{th:weak}. Taking the product proves~\eqref{eq:defect}.
\end{proof}

\paragraph{A space representing the extra paths.}
When the target is a space~$Z$, one can see the factors in~\eqref{eq:defect} in a single cell complex. Start with the interval~$I$ for~$\ell$. Attach a~$j$-disc along its globular boundary~$S^{j-1}$ for each further generator, including an~$(n+1)$-disc for every displayed equation. Take the homotopy pushouts with attaching maps formed in the universal preceding label, as in Section~\ref{sec:weak}. Denote the space under~$I$ so obtained by~$Q_n$. Mapping a disc into~$Z$ over its two hemispheres is precisely a path between their labels relative to the equator. Hence~$Q_n$ represents the independent-path convention in spaces.

\begin{corollary}\label{cor:wedge}
Under~$I$ there is an equivalence
\begin{equation*}
 Q_n\simeq\bigvee_{e_{n-1}} S^{n+1}
\end{equation*}
where the structure map on the right is constant at the wedge point. For a path~$\ell:x\to y$ in~$Z$ this gives
\begin{equation*}
 \Lab_n^\free(Z;\ell)\simeq\big(\Omega_x^{n+1}Z\big)^{e_{n-1}}\,.
\end{equation*}
\end{corollary}
\begin{proof}
Let~$K_n$ be the space formed by just the retained cells. In a space every path is an equivalence, and any unit~$u$ for a pair of paths in the sense of a cell~$1_x\to r\ell$ is admissible. Indeed it determines an equivalence from the reverse of~$\ell$ to~$r$ by the unit correspondence. Thus even for~$n=2$ no restriction on the retained labels is needed. The proof of Theorem~\ref{prop:pell} shows that~$\Map(K_n,Z)\to\Map(I,Z)$ is an equivalence for every space~$Z$. Yoneda gives~$I\simeq K_n$. All omitted discs attach along maps into~$K_n$. Replacing this contractible base by a point in the homotopy pushout therefore gives an equivalence~$Q_n\to Q_n/K_n$ under~$I$, with the stated wedge as homotopy cofibre. Mapping into~$Z$ and evaluating at the initial vertex of~$I$ proves the second claim.
\end{proof}

One can check the multiplicity directly from the cells. The two generators in each of degrees zero, one and two contribute~$2$ in total, so
\begin{equation*}
 \chi(Q_n)=2+\sum_{j=3}^n(-1)^j 2e_{j-1}+(-1)^{n+1}e_n
          =1+(-1)^{n+1}e_{n-1}\,.
\end{equation*}
The sum telescopes on substituting~$2e_{j-1}=e_j-e_{j-2}$. The collapse of~$K_n$ explains why this numerical identity comes from a wedge of spheres.

\begin{example}
For a nonzero abelian group~$M$, take~$Z=K(M,n+1)$ and a constant~$\ell$. The fibre is the discrete space~$M^{e_{n-1}}$. In dimensions~$2,3,4,5,6$ there are respectively~$1,2,5,12,29$ factors. The other top paths participate in contractible pairs.
\end{example}

\section{Detecting adjoints with weak units}\label{sec:unit}

The formula for~$\Phi$ in Lemma~\ref{lem:mates} makes sense for any proposed unit, even before a counit is known. It suffices to test two fibres of this family. The formulas on representatives use only products of cells of the same dimension. Equality of classes is tested in the realization, as in~\cite[\S\S7 and~9]{Sun}.

\subsection{Two tests in the homotopy bicategory}
Let~$S$ be a globular set with strictly associative, interchanging products~$\#_i$ on cells of the same dimension, written in execution order. Suppose that a unital realization~$|S|$ has the following properties in its homotopy bicategory.
\begin{enumerate}
\item Every one-cell between represented objects is isomorphic to a represented one. For parallel represented one-cells~$v,w$, let~$[v,w]_2$ denote classes of actual two-cells modulo paths in the realized two-cell space with this fixed boundary. The comparison with two-cells between the corresponding arrows of the homotopy bicategory is bijective.
\item The comparison respects compositions up to the coherent constraints of the realization. There are weak one-units~$e_X$ representing arrows isomorphic to~$1_X$, and weak two-units \mbox{$e_a:a\to a$} representing the identity classes.
\end{enumerate}
For~$f:X\to Y$, take candidate data~$r:Y\to X$ and~$\eta:e_X\to f\#_0 r$. For~$a:Z\to X$ and~$b:Z\to Y$ form the map
\begin{align*}
 M_{a,b}:[a\#_0 f,b]_2&\longrightarrow [a\#_0 e_X,b\#_0 r]_2\,,\\
 [\xi]&\longmapsto [(e_a\#_0\eta)\#_1(\xi\#_0 e_r)]\,.
\end{align*}
Choose isomorphisms from the weak one-units to the identities in the homotopy bicategory. After transport the map is
\begin{equation*}
 \overline M_{a,b}:(fa\Rightarrow b)\longrightarrow(a\Rightarrow rb),
 \qquad \xi\longmapsto(r\xi)\cdot(\eta a)\,,
\end{equation*}
where parentheses denote sets of two-cells, and~$\eta$ now has source~$1_X$. We suppress the coherent associators and unitors. Naturality in~$a,b$ identifies the tests at~$e_X,e_Y$ with those at~$1_X,1_Y$.

\begin{proposition}\label{prop:units}
The realization of~$f$ admits a right adjoint if and only if there are~$r,\eta$ as above such that
\begin{equation}\label{eq:twotests}
 \overline M_{r,1_Y}^{-1}(1_r)\ne\varnothing,\qquad
 \overline M_{1_X,f}^{-1}(\eta)=\{1_f\}\,.
\end{equation}
Equivalently, one may require that~$M_{r,e_Y}$ be surjective and~$M_{e_X,f}$ injective.
\end{proposition}
\begin{proof}
Given an adjunction, represent its right adjoint up to isomorphism, transport the adjunction along that isomorphism and represent its unit using the fixed-boundary comparison. The ordinary mate correspondence gives bijections for all~$a,b$, hence both formulations of the tests. Surjectivity and injectivity at the two indicated pairs imply~\eqref{eq:twotests} since~$\overline M_{1_X,f}(1_f)=\eta$.

Conversely, choose~$c:fr\to1_Y$ in the first fibre. Thus~$R=(rc)\cdot(\eta r)=1_r$. Put \mbox{$L=(cf)\cdot(f\eta)$}. Interchange as in~\eqref{eq:inter} gives
\begin{equation*}
 \overline M_{1_X,f}(L)=(rL)\cdot\eta=(Rf)\cdot\eta
 =\eta=\overline M_{1_X,f}(1_f)\,.
\end{equation*}
The second fibre forces~$L=1_f$. This proves the adjunction with the specified unit.
\end{proof}

\begin{example}
Neither test follows from the other, even for functors between ordinary categories. Let~$f:\mathbf 1\to C$ select~$x$, with~$r$ and~$\eta$ uniquely determined. The first test asks for a natural transformation~$\mathrm{const}_x\to 1_C$. The second asks that~$x$ have only its identity endomorphism. In the one-object category of the monoid~$\{0,1\}$ with absorbing zero, the zero component defines such a natural transformation, but~$x$ has two endomorphisms. In a discrete two-object category only the second test holds.

The monoid example also explains the qualification in Corollary~\ref{cor:partial}. Taking the zero component for~$c$ gives~$R=1_r$ but~$L\ne1_f$. This defines a functor on~$\tau_2\K$ separating~$L$ from~$1_f$, whereas~$\tau_2\W$ identifies them.
\end{example}

\subsection{Transport through completion}
The test uses only two-dimensional data. To transport the entire space of coherent labels, we use evaluation in the weak target. The statement works in any finite dimension~$n\geq2$.

\begin{corollary}\label{cor:transfer}
Let~$F:\mathcal Y\to\mathcal Z$ be a functor of~$(\infty,n)$-categories with~$0$-truncated spaces of~$n$-cells over fixed boundaries. The following square is homotopy cartesian.
\begin{equation*}
\begin{tikzcd}
 \Lab_n(\mathcal Y)\arrow[r]\arrow[d]&\Lab_n(\mathcal Z)\arrow[d]\\
 \Mor_1^L(\mathcal Y)\arrow[r]&\Mor_1^L(\mathcal Z)
\end{tikzcd}
\end{equation*}
If~$F$ induces an equivalence on hom objects for every pair of objects, then it reflects left adjoints and induces an equivalence of label spaces for each fixed pair of endpoints.
\end{corollary}
\begin{proof}
Functoriality transports the structural comparisons in the boundaries, so evaluation commutes with~$F$. Both vertical maps are equivalences by Corollary~\ref{cor:finiteweak}. For reflection, choose a right adjoint of~$Ff$ and lift it up to equivalence using the equivalence on the hom object with reversed endpoints. Transport the adjunction to this image. The induced hom functors in the homotopy bicategories are fully faithful, so the unit and counit lift and the triangle identities are reflected. Thus the equivalence of arrow spaces for fixed endpoints restricts to the subspaces of left adjoints. Taking fibres over these endpoints in the evaluation equivalences proves the claim.
\end{proof}

In particular, a completion inducing equivalences on all hom objects preserves coherent labels between represented endpoints. If it is also essentially surjective, this holds with varying endpoints. The use of weak units in Proposition~\ref{prop:units} depends only on the local comparison in~\cite[Definition~7.1, Proposition~7.4 and \S9]{Sun}.

For the four-dimensional application, let~$|S|$ be an~$(\infty,4)$-category with~$0$-truncated spaces of four-cells over fixed boundaries. For a represented arrow~$f$, the fibre of~$\Lab_4(|S|)$ over~$f$ is contractible if some~$r,\eta$ satisfy~\eqref{eq:twotests} and empty otherwise, by Proposition~\ref{prop:units} and Corollary~\ref{cor:finiteweak}.

Suppose also that over every represented boundary the actual~$j$-cells surject onto the components of the realized cell space for~$1\leq j\leq4$, bijectively for~$j=4$. Each label over~$f$ then has representatives with comparison paths. Order the generators by their attachments and choose a representative just once for each shared formal face. For a composite face, first represent its lower boundary and transport its realized value to that boundary. Choose a representative of the resulting component and a path to it. Do this for both faces of the next generator using the same lower identifications. Transport the generator along those paths and use the component hypothesis once more. The two sides of a top equation are transported along the same boundary identification, so their classes still agree and the chosen four-cell representatives coincide. A representative chosen after transport for a composite face need not be the strict composite of the chosen representatives in~$S$. The contractibility assertion concerns the realized label. It places no uniqueness condition on these additional representatives or paths.

\end{document}